\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A short proof that a countable group that is not amenable has uncountably many outer actions on every factor N isomorphic to its tensor product with the hyperfinite II_1 factor},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\vnt}{\mathbin{\overline{\otimes}}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}

\newcommand{\Aut}{\operatorname{Aut}}

\title{A short proof that a countable group\\ that is not amenable has uncountably many\\ outer actions on every factor \(N\cong N\vnt R\)}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(R\) be the hyperfinite factor of type \(\II_1\), and let \(N\) be a factor with separable predual and \(N\cong N\vnt R\), for example an injective factor that is not of type \(\mathrm I\). We consider the actions \(\alpha\) of a countable group \(G\) on \(N\) for which every \(\alpha_g\) with \(g\ne e\) is a limit of inner automorphisms and is not centrally trivial; for \(N=R\) these are the outer actions. If \(G\) is amenable, then all these actions are cocycle conjugate by theorems of Ocneanu and Masuda. We give a short proof that otherwise there are uncountably many of them, a set with the cardinality of the continuum, such that no two are outer conjugate. So for each of these factors \(N\) the uniqueness of the action characterizes the amenable groups.

For \(N=R\) this is a theorem of Brothier and Vaes, and a lemma in their paper also covers the factors \(N\) of type \(\II\). Before them Kawahigashi, for some groups with property (T), and Popa, for all infinite groups with this property and for others, had found uncountably many actions on \(R\) of which no two are cocycle conjugate. For factors of type \(\III\) in general we have not found the statement in the literature. The proof of Brothier and Vaes uses Popa's deformation of Bernoulli shifts. We use actions of the same form, but our proof needs no such deformation and works for all types of factors. It uses a spectral gap that all our actions have in common, a counting argument with separability, and an elementary argument with bimodules.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The theorem}

Let \(R\) be the hyperfinite factor of type \(\II_1\) with separable predual. Ocneanu \cite{Ocn85} proved that any two actions of a countable amenable group on \(R\) by outer automorphisms are cocycle conjugate, and Jones \cite{Jon83b} proved that no other countable group has this property. For groups that are not amenable the natural question is how many different actions there are. Kawahigashi \cite[Corollary~9]{Kaw91} proved, starting from a family of actions of M.~Choda \cite{Cho85,Cho86}, that each of the groups \(\mathrm{SL}(n,\ZZ)\), \(n\ge3\), and \(\mathrm{Sp}(n,\ZZ)\), \(n\ge2\), has uncountably many ergodic outer actions on \(R\) of which no two are cocycle conjugate. Popa \cite{Pop06} found uncountably many actions, no two of them outer conjugate, for all groups that have an infinite normal subgroup with the relative property (T), and Brothier and Vaes \cite[Theorem~B]{BrV15} found them for all countable groups that are not amenable.

Ocneanu's theorem has a form for other factors. Let \(N\) be a factor with separable predual and \(N\cong N\vnt R\). We give \(\Aut(N)\) the topology of pointwise norm convergence on the predual. An automorphism \(\gamma\) of \(N\) is called \emph{centrally trivial} \cite{Con75} if \(\gamma(x_n)-x_n\to0\) \(\sigma\)-strongly\(^*\) for every bounded sequence \((x_n)\) in \(N\) with \(\|x_n\omega-\omega x_n\|\to0\) for all \(\omega\in N_*\). In the case of an amenable group \(G\) all actions \(\alpha\) on \(N\) for which every \(\alpha_g\) with \(g\ne e\) belongs to the closure of the group of inner automorphisms and is not centrally trivial are cocycle conjugate \cite{Ocn85}, \cite[Theorem~3.1]{Mas07}. For \(N=R\) every automorphism is a limit of inner ones, and only the inner automorphisms are centrally trivial \cite[Theorem~3.2]{Con77}. So for \(N=R\) these are the outer actions.

Two actions \(\alpha\) and \(\beta\) of \(G\) on factors \(N\) and \(N_1\) are called \emph{outer conjugate} if there are an isomorphism \(\Phi\) of \(N\) onto \(N_1\) and unitary elements \(w_g\in N_1\) with \(\beta_g=\Ad w_g\circ\Phi\alpha_g\Phi^{-1}\) for all \(g\in G\). They are \emph{cocycle conjugate} if one can choose the function \(w\) as a cocycle. So actions that are not outer conjugate are not cocycle conjugate. Brothier and Vaes \cite[p.~777]{BrV15} also allow an automorphism of the group: we say that \(\alpha\) and \(\beta\) are outer conjugate \emph{up to an automorphism of \(G\)} if \(\beta\) is outer conjugate to the action \(g\mapsto\alpha_{\delta(g)}\) for some \(\delta\in\Aut(G)\).

\begin{maintheorem}\label{thm:A}
Let \(N\) be a factor with separable predual and \(N\cong N\vnt R\), and let \(G\) be a countable group that is not amenable. There is a set of actions \(\alpha\) of \(G\) on \(N\) that has the cardinality of the continuum such that every \(\alpha_g\) with \(g\ne e\) is a limit of inner automorphisms and is not centrally trivial, and no two of the actions are outer conjugate, even up to an automorphism of \(G\).
\end{maintheorem}

The factor \(N\) can be of type \(\II_1\), \(\II_\infty\) or \(\III\). By the classification of the injective factors \cite{Con76,Haa87} the theorem applies to every injective factor with separable predual that is not of type~\(\mathrm I\), for instance to the Powers factors and to the injective factor of type \(\III_1\). The actions in the theorem are trivial on the flow of weights of \(N\). Together with the theorem for amenable groups we get:

\begin{maincorollary}\label{cor:B}
Let \(N\) be a factor with separable predual and \(N\cong N\vnt R\). A countable group \(G\) is amenable if and only if all actions \(\alpha\) of \(G\) on \(N\) such that every \(\alpha_g\) with \(g\ne e\) is a limit of inner automorphisms and is not centrally trivial are cocycle conjugate. If \(G\) is not amenable, there are uncountably many classes of such actions.
\end{maincorollary}

For factors of type \(\II\) the theorem can be read off from the paper of Brothier and Vaes. Their Lemma~3.3 holds for every factor \(D\) of type \(\II_1\) or \(\II_\infty\) with a suitable action of a group \(\Lambda\), and for \(D=N\vnt\bigotimes_\Lambda M_2(\CC)\) it distinguishes the actions \(\id_N\otimes\alpha\) on \(N\vnt R\), where \(\alpha\) runs through the actions of their Theorem~B. For groups that contain a free group with two generators, and for some other groups, Gardella and Lupini \cite[Corollary~4.7]{GaL21} found uncountably many actions on \(M\vnt R\), no two of them cocycle conjugate, for every finite factor \(M\). Their method is another one. It also does without Popa's deformation, but they remark that it does not reach all groups that are not amenable.

If \(N\) is the injective factor of type \(\III_1\) and \(G\) is not amenable, then the noncommutative Bernoulli shifts of \(G\) on \(\bigotimes_G(P,\varphi)\cong N\), where \(P\) is a factor of type \(\mathrm I\) and \(\varphi\) is a faithful normal state, give uncountably many classes of cocycle conjugate actions: the crossed products are full factors, and Connes's invariant \(\mathrm{Sd}\) distinguishes them \cite{Con74}, \cite[Section~1 and Lemma~2.7]{VaV15}. For the other factors of type \(\III\) we found no statement in the literature. But here too the theorem follows from the lemma of Brothier and Vaes, if one goes to the core; see Remark~\ref{r:brv}. The main point of this paper is a short and elementary proof, without the deformation of Bernoulli shifts.

\subsection{The idea of the proof}

The actions have the form of the actions in \cite[Theorem~B]{BrV15}, but with other groups \(\Lambda\): Brothier and Vaes assume that the elements of \(\Lambda\) with finitely many conjugates form a group without torsion, and we take abelian torsion groups, for which it is easy to see that the factor is hyperfinite. Our proof also follows their plan: first a unitary element carries the fixed point algebra of one action onto that of the other one, and then the position of this algebra determines the group \(\Lambda\), here up to finite groups. In the first step Brothier and Vaes use the spectral gap of the shift together with Popa's deformation; we use the spectral gap together with an argument with separability. In the second step they use mixing techniques of Popa and \cite[Lemma~8.4]{IPP08}; we use an elementary argument with bimodules. For an infinite set \(S\) of primes let \(\Lambda_S\) be the direct sum of the groups \(\ZZ/p\ZZ\) with \(p\in S\). There is an action \(\alpha^S\) of \(G\) on a hyperfinite factor \(R_S\) with the following properties. The fixed point algebra \(P_S\) is a crossed product \(B_S\rtimes\Lambda_S\), and on the orthogonal complement of \(L^2(P_S)\) in \(L^2(R_S)\) the group \(G\) acts by a multiple of its regular representation. We take the actions \(\id\otimes\alpha^S\) on \(N\vnt R_S\cong N\).

Suppose that uncountably many of these actions are outer conjugate to one action \(\alpha\) on \(N\). Then all of them are conjugate to actions of the form \(\Ad w_g\circ\alpha_g\), and since the unitary group of \(N\) is separable, there are two for which the elements \(w_g\) are near to each other for all \(g\) in a given finite set. Because \(G\) is not amenable, the regular representation has no almost invariant vectors. So every element of norm at most \(1\) that is fixed by one of the two actions is near to an element that is fixed by the other one. The two fixed point algebras are near to each other, and so there is a unitary element of \(N\) that carries one onto the other. This argument with separability was used by Connes \cite{Con80} for groups with property (T); see also \cite{GaP05}. Kawahigashi used it for actions of these groups on factors of type \(\II_1\) with separable predual: the cocycles that lead from one ergodic action to other ergodic actions form at most countably many cohomology classes, and for every action the fixed point algebra depends continuously on the cocycle \cite[Theorem~7 and Proposition~5]{Kaw91}. For groups without property (T) this continuity can fail; see Remark~\ref{r:notcontinuous}. In its place we use that all our actions have the same spectral gap. It remains to see that the position of \(P_S\) in \(R_S\) determines \(S\) up to finitely many primes. For this we look at the bimodules in \(L^2(P)\) over the two algebras \(B_S\) and \(B_{S'}\) in the same fixed point algebra~\(P\). The groups \(\Lambda_S\) and \(\Lambda_{S'}\) act on the set of the equivalence classes of the irreducible bimodules, both actions are transitive, and they commute. So \(\Lambda_S\) and \(\Lambda_{S'}\) are isomorphic up to finite groups. If \(N\) is infinite, we go to the core and cut it down with a finite projection.

Brothier and Vaes prove more for their groups \(\Lambda\), which need not be abelian: the actions are outer conjugate, up to an automorphism of \(G\), only if the groups \(\Lambda\) are isomorphic. The proof given here shows only that every class contains at most countably many of our actions.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its results have not yet been reviewed and understood in full by a human reader.

\section{Subfactors that are near to each other}\label{sec:near}

Let \(P\) and \(Q\) be factors of type \(\II_1\). A \emph{\(P\)-\(Q\)-bimodule} is a Hilbert space \(K\) with commuting normal representations of \(P\) and of the opposite algebra of \(Q\), which we write as multiplications from the left and from the right. Let \(\dim_P(K)\) and \(\dim(K_Q)\) be its dimensions as a module over \(P\) and over the opposite algebra of \(Q\), so that \(\dim_P(L^2(P))=1\). If \(P\) and \(Q\) are subfactors of a factor \(N\) of type \(\II_1\), then \(L^2(N)\) is a \(P\)-\(Q\)-bimodule, and so are its closed subspaces that are invariant under the multiplications with \(P\) from the left and with \(Q\) from the right. The involution \(J\) of \(L^2(N)\) exchanges left and right. So \(JK\) is a \(Q\)-\(P\)-bimodule with \(\dim_Q(JK)=\dim(K_Q)\) and \(\dim((JK)_P)=\dim_P(K)\). For \(x\in N\) we write \(\hat x\) if we regard \(x\) as a vector in \(L^2(N)\), and \(\|x\|_2\) is its norm.

We use two facts from \cite[Section~2]{Jon83}. If a factor \(\cQ\) of type \(\II_1\) acts on \(K\) and its commutant is finite, then \(\dim_{\cQ}(K)\dim_{\cQ'}(K)=1\). If \(P\) is a subfactor of \(\cQ\), then \(\dim_P(K)=\dim_P(L^2(\cQ))\dim_{\cQ}(K)\).

\begin{lemma}\label{l:bimoduledim}
Let \(K\ne0\) be a \(P\)-\(Q\)-bimodule with finite dimensions \(\ell=\dim_P(K)\) and \(r=\dim(K_Q)\). Let \(\cQ\) be the commutant of the right multiplications with the elements of \(Q\) on \(K\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\cQ\) is a factor of type \(\II_1\) that contains \(P\), and \(\dim_P(L^2(\cQ))=\ell r\ge1\).
\item If \(\ell r<2\), then \(\ell r=1\) and \(\cQ=P\).
\item If \(K\) contains \(n\) mutually orthogonal bimodules \(\ne0\), then \(n^2\le\ell r\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since \(r\) is finite, \(\cQ\) is a factor of type \(\II_1\), and \(\dim_{\cQ}(K)=r^{-1}\). So \(\ell=\dim_P(L^2(\cQ))\,r^{-1}\), and \(\dim_P(L^2(\cQ))\ge1\) because \(L^2(P)\subseteq L^2(\cQ)\).

(b) Suppose that \(\cQ\ne P\). The orthogonal complement \(L\) of \(L^2(P)\) in \(L^2(\cQ)\) is a \(P\)-\(P\)-bimodule, and \(\dim_P(L)=\ell r-1\). The involution of \(L^2(\cQ)\) shows that also \(\dim(L_P)=\ell r-1\). By (a) for \(L\) we have \((\ell r-1)^2\ge1\), and so \(\ell r\ge2\).

(c) Let \(\ell_i\) and \(r_i\) be the dimensions of the bimodules. By (a) \(\ell_ir_i\ge1\), and so \(n\le\sum_i(\ell_ir_i)^{1/2}\le(\sum_i\ell_i)^{1/2}(\sum_ir_i)^{1/2}\le(\ell r)^{1/2}\).
\end{proof}

For a subfactor \(P\) of a factor \(N\) of type \(\II_1\) let \(E_P\) be the conditional expectation of \(N\) onto \(P\) that preserves the trace. Up to the value of the constant the next lemma is contained in \cite[Theorem~5.4]{PSS04}. The first part of the proof is an averaging argument of Christensen \cite[Section~4]{Chr79}; with Lemma~\ref{l:bimoduledim} the rest is short.

\begin{lemma}\label{l:closefactors}
Let \(P\) and \(Q\) be subfactors of type \(\II_1\) of a factor \(N\) of type \(\II_1\) with \(P'\cap N=Q'\cap N=\CC\). Suppose that \(\|x-E_Q(x)\|_2\le\frac1{15}\) for all \(x\in P\) with \(\|x\|\le1\) and \(\|y-E_P(y)\|_2\le\frac1{15}\) for all \(y\in Q\) with \(\|y\|\le1\). Then there is a unitary element \(u\in N\) with \(uPu^*=Q\).
\end{lemma}

\begin{proof}
Let \(\delta=\frac1{15}\), and let \(\tau\) be the tracial state of \(N\). The commutant \(\cQ\) of the right multiplications with elements of \(Q\) on \(L^2(N)\) is a semifinite factor that contains \(N\). Let \(\Tr\) be the trace on \(\cQ\) with \(\Tr(p)=\dim((pL^2(N))_Q)\) for projections \(p\), and let \(e\in\cQ\) be the projection onto \(L^2(Q)\). Then \(\Tr(e)=1\), \(exe=E_Q(x)e\) for \(x\in N\) and \(\Tr(ye)=\tau(y)\) for \(y\in Q\). For unitary elements \(v\in P\) it follows that
\[
\Tr\bigl((e-vev^*)^2\bigr)=2-2\Tr(evev^*e)=2-2\|E_Q(v)\|_2^2=2\|v-E_Q(v)\|_2^2\le2\delta^2 .
\]
Let \(C\) be the closed convex hull of the set of the elements \(vev^*\) in the Hilbert space \(L^2(\cQ,\Tr)\). It consists of operators in \(\cQ\) between \(0\) and \(1\). The element \(h\) of \(C\) with the smallest norm is unique, so \(h\) commutes with \(P\). We have \(\|h-e\|_{2,\Tr}\le\sqrt2\,\delta\). Moreover \(\|vev^*\hat1-\hat1\|=\|E_Q(v^*)-v^*\|_2\le\delta\), and so \(\|h\hat1-\hat1\|\le\delta\), because on bounded sets of operators the convergence in \(L^2(\cQ,\Tr)\) implies the strong convergence. Let \(f\) be the spectral projection of \(h\) for \([\frac12,1]\). Since \((1-2h)f\le0\le(1-2h)(1-f)\), we have
\[
\|h-e\|_{2,\Tr}^2-\|h-f\|_{2,\Tr}^2=\Tr((1-2h)e)-\Tr((1-2h)f)\ge0 .
\]
So \(\|f-e\|_{2,\Tr}\le2\sqrt2\,\delta\) and \(\Tr(f)\le(1+2\sqrt2\,\delta)^2\). Since \(1-f\le4(1-h)^2\), we have \(\|f\hat1-\hat1\|\le2\|h\hat1-\hat1\|\le2\delta\).

We exchange \(P\) and \(Q\), and left and right. This gives a projection \(g\) on \(L^2(N)\) that commutes with the multiplications with \(P\) from the left and with \(Q\) from the right, such that \(\dim_P(gL^2(N))\le(1+2\sqrt2\,\delta)^2\) and \(\|g\hat1-\hat1\|\le2\delta\). Since \(\|fg\hat1-\hat1\|\le4\delta<1\), we have \(fg\ne0\). The partial isometry in the polar decomposition of \(fg\) commutes with the same multiplications, and it maps a subspace of \(gL^2(N)\) onto a subspace \(K\ne0\) of \(fL^2(N)\). So \(K\) is a \(P\)-\(Q\)-bimodule with
\[
\dim_P(K)\dim(K_Q)\le(1+2\sqrt2\,\delta)^4<2 .
\]
By Lemma~\ref{l:bimoduledim} (b) the product is \(1\), and \(P\) is the commutant of the right multiplications with the elements of \(Q\) on \(K\). If necessary we replace \(P\), \(Q\) and \(K\) by \(Q\), \(P\) and \(JK\). So we can assume that \(r=\dim(K_Q)\le1\).

As a module over \(Q\) the space \(K\) is isomorphic to \(pL^2(Q)\) with a projection \(p\in Q\) of trace \(r\). Let \(\zeta\in K\) be the vector that corresponds to \(\hat p\). The multiplications with elements of \(P\) from the left become the multiplications with the elements of \(pQp\). So there is an isomorphism \(\theta\) of \(P\) onto \(pQp\) with \(x\zeta=\zeta\theta(x)\) for \(x\in P\), and \(\zeta p=\zeta\), \(\|\zeta\|^2=r\). We regard \(\zeta\in L^2(N)\) as a closed operator that is affiliated with \(N\). For unitary \(x\in P\) we have \(x\zeta\zeta^*x^*=\zeta\theta(x)\theta(x)^*\zeta^*=\zeta p\zeta^*=\zeta\zeta^*\). So the spectral projections of \(\zeta\zeta^*\) belong to \(P'\cap N=\CC\), and \(\zeta\zeta^*=r1\). Since \(N\) is finite, \(w=r^{-1/2}\zeta\) is a unitary element of \(N\). From \(wp=w\) it follows that \(p=1\). So \(\theta(P)=Q\) and \(w^*xw=\theta(x)\) for \(x\in P\), that is, \(w^*Pw=Q\).
\end{proof}

\section{The actions}\label{sec:actions}

Part (a) of the first lemma is essentially \cite[Lemma~1]{Jon83b}, which Jones found with K.~Schmidt.

\begin{lemma}\label{l:shiftgap}
Let \(G\) be a countable group.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(I\) be a countable set, let \(P_0\) be a finite factor with the tracial state \(\tau_0\), and let \(G\) act on \(P=\bigotimes_{G\times I}(P_0,\tau_0)\) by the translations of \(G\). The representation of \(G\) on the orthogonal complement of \(\hat1\) in \(L^2(P)\) is contained in a multiple of the regular representation. The same is true for the tensor product of this representation with any other unitary representation of~\(G\).
\item If \(G\) is not amenable, then there are a finite set \(F\subseteq G\) and a number \(\kappa\) such that
\begin{equation}\label{e:shiftgap}
\|\xi\|^2\le\kappa^2\sum_{g\in F}\|V(g)\xi-\xi\|^2
\end{equation}
for every representation \(V\) that is contained in a multiple of the regular representation and every vector \(\xi\) in its space.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(K\) be the orthogonal complement of \(\hat1\) in \(L^2(P_0)\). The orthogonal complement of \(\hat1\) in \(L^2(P)\) is the direct sum of the spaces \(K^{\otimes T}\), where \(T\) runs through the finite nonempty subsets of \(G\times I\). The group \(G\) permutes the sets \(T\). The stabilizer of \(T\) acts on \(T\) without fixed points, except for \(e\), and therefore it is finite. So the representation is a direct sum of representations that are induced from finite subgroups, and these are contained in multiples of the regular representation \(\lambda_G\). For a unitary representation \(V'\) the operator \(\delta_g\otimes\zeta\mapsto\delta_g\otimes V'(g)^{-1}\zeta\) carries \(\lambda_G\otimes V'\) to a multiple of \(\lambda_G\).

(b) By the theorem of Hulanicki and Kesten \cite{Hul66,Kes59} the regular representation of \(G\) has no almost invariant unit vectors. This gives \eqref{e:shiftgap} for \(V=\lambda_G\). If the inequality is true for a representation, then it is true for its multiples and for its subrepresentations.
\end{proof}

From now on \(G\) is a countable group that is not amenable. Then \(G\) is infinite. Let \(\cS\) be the set of all infinite sets of prime numbers, and let \(\tr\) be the tracial state of \(M_2(\CC)\). For \(S\in\cS\) let
\[
\Lambda_S=\bigoplus_{p\in S}\ZZ/p\ZZ,\qquad D_S=\bigotimes_{G\times\Lambda_S}(M_2(\CC),\tr),\qquad B_S=\bigotimes_{\Lambda_S}(M_2(\CC),\tr).
\]
The group \(\Lambda_S\) acts on \(D_S\vnt B_S\) by translations of the index sets, and we define
\[
R_S=(D_S\vnt B_S)\rtimes\Lambda_S,\qquad P_S=B_S\rtimes\Lambda_S\subseteq R_S .
\]
We write \(\lambda(s)\) for the canonical unitary elements of \(R_S\). The translations of \(G\times\Lambda_S\) by the elements of \(G\) define an action of \(G\) on \(D_S\) that commutes with the action of \(\Lambda_S\). So there is an action \(\alpha^S\) of \(G\) on \(R_S\) that is given by these translations on \(D_S\) and that fixes all elements of \(B_S\) and all \(\lambda(s)\) with \(s\in\Lambda_S\).

\begin{lemma}\label{l:shiftpair}
Let \(S\in\cS\), and let \(M\) be a finite factor. Let \(N=M\vnt R_S\), \(P=M\vnt P_S\), \(B=M\vnt B_S\) and \(\gamma=\id_M\otimes\alpha^S\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(N\), \(P\) and \(B\) are factors of type \(\II_1\), and \(R_S\cong R\). We have \(P=B\rtimes\Lambda_S\), where the elements \(\ne0\) of \(\Lambda_S\) act by outer automorphisms, and \(P'\cap N=\CC\).
\item Let \(\cF\) be the set of all functions \(f:G\times\Lambda_S\to\{0,1,2,3\}\) with finite support. There are unitary elements \(e_f\in D_S\), \(f\in\cF\), that commute with \(B\) such that \(e_0=1\), \(\lambda(s)e_f\lambda(s)^*=e_{sf}\) for \(s\in\Lambda_S\), and \(L^2(N)\) is the orthogonal sum of the subspaces \(L^2(P)e_f\). For \(f\ne0\) there are only finitely many \(s\in\Lambda_S\) with \(sf=f\).
\item \(P\) is the fixed point algebra of \(\gamma\), and \(\gamma_g\) is outer for \(g\ne e\). The representation of \(G\) on the orthogonal complement of \(L^2(P)\) in \(L^2(N)\) that is given by \(\gamma\) is contained in a multiple of the regular representation.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) Let \(e_0=1\), \(e_1\), \(e_2\), \(e_3\) be an orthonormal basis of \(M_2(\CC)\) for the scalar product \(\tr(b^*a)\) that consists of unitary matrices. For \(f\in\cF\) let \(e_f\) be the product of the elements \(e_{f(j)}\) at the places \(j\). These elements form an orthonormal basis of \(L^2(D_S)\), and the first statements are clear. The space \(L^2(N)\) is the orthogonal sum of the subspaces \(L^2(B)e_f\lambda(s)\) with \(f\in\cF\) and \(s\in\Lambda_S\). The closure \(L^2(P)e_f\) of \(Pe_f\) is the sum of the subspaces \(L^2(B)\lambda(s)e_f=L^2(B)e_{sf}\lambda(s)\) with \(s\in\Lambda_S\). Since \(f\mapsto sf\) is a bijection of \(\cF\), every subspace occurs for exactly one \(f\). If \(sf=f\), then \(s\) permutes the points of the finite support of \(f\), and it has no fixed points if \(s\ne0\). So there are only finitely many such \(s\) if \(f\ne0\).

(a) Let \(s\in\Lambda_S\), \(s\ne0\), and let \(\kappa_s\) be the translation by \(s\) on \(B\) or on \(M\vnt D_S\vnt B_S\). Let \(x_n\) be copies of a unitary matrix with trace \(0\) at places that leave every finite set. They form a central sequence, and \(\|\kappa_s(x_n)-x_n\|_2^2=2\). So \(\kappa_s\) is not inner, and \(N\) and \(P\) are factors with \(B'\cap P=\CC\). For \(M=\CC\) the algebra \(R_S\) is generated by an increasing sequence of finite-dimensional algebras, because \(\Lambda_S\) is the union of an increasing sequence of finite subgroups and each of them leaves arbitrarily large finite sets of places invariant. So \(R_S\cong R\).

Let \(x\in P'\cap N\) and \(x=\sum_sx(s)\lambda(s)\) with \(x(s)\in M\vnt D_S\vnt B_S\). We write \(x(s)=\sum_fb_{s,f}e_f\) with \(b_{s,f}=E_B(x(s)e_f^*)\in B\). For \(b\in B\) we have \(bx(s)=x(s)\kappa_s(b)\) and so \(bb_{s,f}=b_{s,f}\kappa_s(b)\). Since \(\kappa_s\) is outer for \(s\ne0\), it follows that \(b_{s,f}=0\) for \(s\ne0\), and \(b_{0,f}\in\CC\). So \(x\) belongs to \(D_S\), and it is fixed by the translations with the elements of the infinite group \(\Lambda_S\). By Lemma~\ref{l:shiftgap} (a) for \(\Lambda_S\) in place of \(G\) it is a number.

(c) The formula \(e_f\otimes b\lambda(s)\mapsto be_f\lambda(s)\) defines a unitary operator of \(L^2(D_S)\otimes L^2(P)\) onto \(L^2(N)\). It carries the tensor product of the representation on \(L^2(D_S)\) with the trivial representation on \(L^2(P)\) to the representation that is given by \(\gamma\), and \(\CC\hat1\otimes L^2(P)\) to \(L^2(P)\). So the last statement follows from Lemma~\ref{l:shiftgap} (a). Since \(G\) is infinite, the regular representation has no invariant vectors except \(0\). So \(P\) is the fixed point algebra. If \(\gamma_g=\Ad u\), then \(u\in P'\cap N=\CC\), and so \(\gamma_g=\id\) and \(g=e\).
\end{proof}

\section{The position of the fixed point algebra}\label{sec:position}

Ioana, Peterson and Popa \cite[Lemma~8.4]{IPP08} treat the situation of the next lemma for groups with infinite conjugacy classes in place of the abelian groups \(\Lambda_i\); then \(B_1\) and \(B_2\) are conjugate by a unitary element of \(P\).

\begin{lemma}\label{l:regularpair}
Let \(P\) be a factor of type \(\II_1\). For \(i=1,2\) let \(B_i\subseteq P\) be a subfactor of type \(\II_1\) and \(\lambda_i\) a unitary representation of a countable abelian group \(\Lambda_i\) in \(P\) such that \(P\) is the crossed product \(B_i\rtimes\Lambda_i\) with the action \(\Ad\lambda_i(s)\) and that these automorphisms of \(B_i\) are outer for \(s\ne0\). Suppose that \(L^2(P)\) contains \(B_1\)-\(B_2\)-bimodules \(K\ne0\) and \(K'\ne0\) with \(\dim(K_{B_2})<\infty\) and \(\dim_{B_1}(K')<\infty\). Then there are finite subgroups \(\Delta_1\subseteq\Lambda_1\) and \(\Delta_2\subseteq\Lambda_2\) with \(\Lambda_1/\Delta_1\cong\Lambda_2/\Delta_2\).
\end{lemma}

\begin{proof}
Let \(\cA\) be the algebra of all operators on \(L^2(P)\) that commute with the multiplications with \(B_1\) from the left and with \(B_2\) from the right. The closed subspaces that are \(B_1\)-\(B_2\)-bimodules correspond to the projections in \(\cA\). For \(s\in\Lambda_1\) let \(U_s\) be the multiplication with \(\lambda_1(s)\) from the left, and for \(t\in\Lambda_2\) let \(V_t\) be the multiplication with \(\lambda_2(t)^*\) from the right. Then \(\Ad U_s\) and \(\Ad V_t\) define actions of \(\Lambda_1\) and \(\Lambda_2\) on \(\cA\), and these actions commute. Both are ergodic: an element of \(\cA\) that commutes with all \(U_s\) commutes with the multiplications with \(P\) from the left, so it is a multiplication from the right with an element of \(P\), and this element belongs to \(B_2'\cap P=\CC\). For \(V_t\) the argument is the same.

\emph{A bimodule for which both dimensions are finite.} Let \(q\) and \(q'\) be the projections onto \(K\) and \(K'\). The supremum of the projections \(U_sqU_s^*\) is fixed by \(\Lambda_1\), so it is \(1\), and there is an \(s\) with \(q'U_sqU_s^*\ne0\). Since \(U_s\) commutes with the multiplications from the right, \(U_sK\) has the same dimension over \(B_2\) as \(K\). So we can assume that \(q'q\ne0\). The polar decomposition of \(q'q\) gives a partial isometry in \(\cA\) from a subspace \(K_0\ne0\) of \(K\) onto a subspace of \(K'\). So \(\ell=\dim_{B_1}(K_0)\) and \(r=\dim((K_0)_{B_2})\) are finite. By Lemma~\ref{l:bimoduledim} (c) we can choose \(K_0\) such that it contains no bimodules except \(0\) and \(K_0\). Then the projection \(q_0\) onto \(K_0\) is a minimal projection of \(\cA\).

\emph{Two transitive actions.} Let \(z\) be the central support of \(q_0\) in \(\cA\). It is a minimal projection of the centre of \(\cA\). Let \(I\) be the set of all minimal projections of the centre. Both groups act on \(I\). The sum of the projections in an orbit is fixed by the group, and so it is \(1\). Hence both actions on \(I\) are transitive. Let \(\Delta_1\) and \(\Delta_2\) be the stabilizers of \(z\). Since the groups are abelian, \(\Lambda_i/\Delta_i\) acts simply transitively on \(I\). For \(s\in\Lambda_1\) there is exactly one \(\varphi(s)\in\Lambda_2/\Delta_2\) with \(s\cdot z=\varphi(s)\cdot z\). Since the two actions commute,
\[
(s+s')\cdot z=s\cdot(\varphi(s')\cdot z)=\varphi(s')\cdot(s\cdot z)=(\varphi(s')+\varphi(s))\cdot z .
\]
So \(\varphi\) is a homomorphism. It is surjective, and its kernel is \(\Delta_1\).

\emph{The stabilizers are finite.} Let \(s\in\Delta_1\). The projections \(q_0\) and \(U_sq_0U_s^*\) are minimal in the factor \(\cA z\), so there is a partial isometry \(W\in\cA\) from \(U_sK_0\) onto \(K_0\). Then \(u_s=WU_s|_{K_0}\) is a unitary operator on \(K_0\). It commutes with the multiplications with \(B_2\) from the right, and
\[
u_sb=\sigma_s(b)u_s\quad(b\in B_1),\qquad\sigma_s=\Ad\lambda_1(s) .
\]
Let \(\cQ\supseteq B_1\) be the commutant of the multiplications with \(B_2\) from the right on \(K_0\). For \(s\ne t\) in \(\Delta_1\) the conditional expectation \(a\) of \(u_su_t^*\) onto \(B_1\) satisfies \(ab=\sigma_s\sigma_t^{-1}(b)a\) for \(b\in B_1\). Since \(\sigma_s\sigma_t^{-1}\) is outer and \(B_1\) is a factor, \(a=0\). So the subspaces \(L^2(B_1)u_s\) of \(L^2(\cQ)\) with \(s\in\Delta_1\) are mutually orthogonal. Each of them has the dimension \(1\) over \(B_1\), and by Lemma~\ref{l:bimoduledim} (a) the number of elements of \(\Delta_1\) is at most \(\ell r\). We exchange left and right and see that \(\Delta_2\) is finite.
\end{proof}

\begin{proposition}\label{p:closeactions}
Let \(G\) be a countable group that is not amenable. There are a finite set \(F\subseteq G\) and an \(\eps>0\) with the following property. Let \(N\) be a factor of type \(\II_1\), and let \(\gamma\) and \(\gamma'\) be actions of \(G\) on \(N\) that are conjugate to the actions \(\id_M\otimes\alpha^S\) on \(M\vnt R_S\) and \(\id_{M'}\otimes\alpha^{S'}\) on \(M'\vnt R_{S'}\), where \(M\) and \(M'\) are finite factors and \(S,S'\in\cS\). If \(\|\gamma_g(x)-\gamma_g'(x)\|_2\le\eps\) for all \(g\in F\) and all \(x\in N\) with \(\|x\|\le1\), then \(S\) and \(S'\) differ only by finitely many elements.
\end{proposition}

\begin{proof}
Let \(F\) and \(\kappa\) be as in Lemma~\ref{l:shiftgap} (b), and let \(\eps>0\) satisfy \(\kappa|F|^{1/2}\eps\le\frac1{15}\). Let \(P\) and \(Q\) be the fixed point algebras of \(\gamma\) and \(\gamma'\). Let \(x\in P\) with \(\|x\|\le1\). Then \(\|\gamma'_g(x)-x\|_2\le\eps\) for \(g\in F\). The vector \(x-E_Q(x)\) is orthogonal to \(L^2(Q)\), and by Lemma~\ref{l:shiftpair} (c)
\[
\|x-E_Q(x)\|_2^2\le\kappa^2\sum_{g\in F}\|\gamma_g'(x)-x\|_2^2\le\kappa^2|F|\eps^2 .
\]
So the distance is at most \(\frac1{15}\). We can exchange \(P\) and \(Q\). By Lemma~\ref{l:closefactors} there is a unitary element \(u\in N\) with \(uQu^*=P\).

We carry the subalgebras and elements of \(M\vnt R_S\) in Lemma~\ref{l:shiftpair} to \(N\) by the isomorphism that belongs to \(\gamma\), and we carry those of \(M'\vnt R_{S'}\) to \(N\) by the isomorphism that belongs to \(\gamma'\), followed by \(\Ad u\). The first ones get the index \(1\) and the second ones the index \(2\). So \(P=B_1\rtimes\Lambda_1=B_2\rtimes\Lambda_2\) with \(\Lambda_1=\Lambda_S\) and \(\Lambda_2=\Lambda_{S'}\), and \(L^2(N)\) is the orthogonal sum of the subspaces \(L^2(P)e_f^1\) with \(f\in\cF_1\), and also of the subspaces \(L^2(P)e^2_h\) with \(h\in\cF_2\).

\emph{A bimodule.} Let \(f\in\cF_1\) with \(f\ne0\), and let \(\xi=e_f^1\). The component of \(\xi\) in \(L^2(P)e_h^2\) is \(x_he_h^2\) with \(x_h=E_P(\xi(e_h^2)^*)\). So \(\sum_h\|x_h\|_2^2=\|\xi\|_2^2=1\). Since \(\xi\) is orthogonal to \(L^2(P)\), we have \(x_0=0\). So there is an \(h\ne0\) with \(x_h\ne0\). Let \(\eta=e_h^2\). The map \(y\mapsto E_P(\xi y\eta^*)\) on \(P\) extends to a bounded operator \(X\) on \(L^2(P)\), and \(X\hat1=\hat x_h\ne0\). Since \(\xi\) commutes with \(B_1\) and \(\eta\) commutes with \(B_2\), we have \(E_P(\xi by\eta^*)=bE_P(\xi y\eta^*)\) for \(b\in B_1\) and \(E_P(\xi yc\eta^*)=E_P(\xi y\eta^*)c\) for \(c\in B_2\). So \(X\) commutes with the multiplications with \(B_1\) from the left and with \(B_2\) from the right. For \(s\in\Lambda_2\)
\[
E_P(\xi\lambda_2(s)\eta^*)=E_P\bigl(\xi(e^2_{sh})^*\bigr)\lambda_2(s)=x_{sh}\lambda_2(s) .
\]
Let \(\zeta_s\in L^2(P)\) be the vector that belongs to \(\lambda_2(s)\), and let \(k\) be the number of the \(s\) with \(sh=h\), which is finite. Then \(\sum_s\|X\zeta_s\|^2=\sum_s\|x_{sh}\|_2^2\le k\). Let \(q\ne0\) be a spectral projection of \(X^*X\) for an interval \([c,\infty)\) with \(c>0\), and let \(K=qL^2(P)\). This is a \(B_1\)-\(B_2\)-bimodule. The space \(L^2(P)\) is the orthogonal sum of the subspaces \(\lambda_2(s)L^2(B_2)\) with \(s\in\Lambda_2\), and as modules over \(B_2\) they are isomorphic to \(L^2(B_2)\). So the definition of the dimension gives
\[
\dim(K_{B_2})=\sum_s\langle q\zeta_s,\zeta_s\rangle\le c^{-1}\sum_s\|X\zeta_s\|^2<\infty .
\]
If we exchange the indices \(1\) and \(2\), we get a \(B_2\)-\(B_1\)-bimodule \(K''\ne0\) in \(L^2(P)\) with \(\dim(K''_{B_1})<\infty\). Then \(K'=JK''\) is a \(B_1\)-\(B_2\)-bimodule with \(\dim_{B_1}(K')<\infty\).

\emph{The end of the proof.} By Lemma~\ref{l:regularpair} there are finite subgroups \(\Delta_1\) and \(\Delta_2\) with \(\Lambda_S/\Delta_1\cong\Lambda_{S'}/\Delta_2\). If \(\Delta\) is a finite subgroup of \(\Lambda_S\) and \(T\) is the set of the primes that divide its order, then \(T\) is a finite subset of \(S\), \(\Delta=\bigoplus_{p\in T}\ZZ/p\ZZ\), and \(\Lambda_S/\Delta\) contains elements of the prime order \(p\) if and only if \(p\in S\setminus T\). So \(S\setminus T_1=S'\setminus T_2\) with finite sets \(T_1\) and \(T_2\).
\end{proof}

\begin{remark}\label{r:notcontinuous}
At the beginning of the proof the spectral gap of both actions is used. For an arbitrary action \(\gamma'\) near \(\gamma\) the fixed point algebras need not be near to each other. Let \(G\) be the free group with the generators \(a\) and \(b\), and let \(h\) and \(k\) be self-adjoint elements of \(R\) such that the unitary elements \(\ee^{\ii h}\) and \(\ee^{\ii k}\) generate \(R\). For \(n\ge1\) let \(g\mapsto w_g\) be the homomorphism of \(G\) into the unitary group of \(R\) with \(w_a=\ee^{\ii h/n}\) and \(w_b=\ee^{\ii k/n}\). The action \(\gamma=\id_R\otimes\alpha^S\) on \(R\vnt R_S\) fixes the elements \(w_g\otimes1\), and so \(\gamma'_g=\Ad(w_g\otimes1)\circ\gamma_g\) defines an action \(\gamma'\) of \(G\). For every \(g\in G\) the elements \(w_g\) converge to \(1\) in the norm if \(n\to\infty\). The fixed point algebra of \(\gamma\) is \(R\vnt P_S\). But the fixed point algebra of \(\gamma'\) is \(1\otimes P_S\) for every \(n\). Indeed, on \(L^2(R\vnt R_S)=L^2(D_S)\otimes L^2(R\vnt P_S)\), as in the proof of Lemma~\ref{l:shiftpair} (c), \(\gamma'\) gives the tensor product of the translations with the representation \(\Ad(w_g\otimes1)\). By Lemma~\ref{l:shiftgap} (a) the representation of \(G\) on the orthogonal complement of \(L^2(R\vnt P_S)\) that is given by \(\gamma'\) is contained in a multiple of the regular representation, so it has no invariant vectors except \(0\). On \(R\vnt P_S\) we have \(\gamma'_g=\Ad(w_g\otimes1)\), and since \(w_a^n\) and \(w_b^n\) generate \(R\), the fixed elements are those of \((R'\cap R)\vnt P_S=1\otimes P_S\). If \(v\in R\) is a unitary element with trace \(0\), then \(v\otimes1\) is fixed by \(\gamma\), and its distance from \(1\otimes P_S\) in the norm \(\|\cdot\|_2\) is \(1\).
\end{remark}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proof}

For \(S\in\cS\) let \(\gamma^S=\id_N\otimes\alpha^S\). This is an action on \(N\vnt R_S\cong N\). Every automorphism of \(R_S\cong R\) is a limit of inner ones \cite[Theorem~3.2]{Con77}, and so all \(\gamma_g^S\) are limits of inner automorphisms. For \(g\ne e\) the automorphism \(\alpha_g^S\) is outer, and so it is not centrally trivial \cite[Theorem~3.2]{Con77}: there is a central sequence \((x_n)\) in \(R_S\) for which \(\alpha_g^S(x_n)-x_n\) does not converge to \(0\). Then \((1\otimes x_n)\) is a central sequence in \(N\vnt R_S\), and \(\gamma_g^S\) is not centrally trivial.

The set \(\cS\) has the cardinality of the continuum. For given \(S\) there are only countably many sets that differ from \(S\) by finitely many elements. So there is a set \(\mathcal T\subseteq\cS\) that has the cardinality of the continuum such that any two different elements of \(\mathcal T\) differ by infinitely many primes. In this section two actions belong to the same class if they are outer conjugate up to an automorphism of \(G\). We show that the actions \(\gamma^S\) with \(S\) in an uncountable subset of \(\mathcal T\) never all belong to the class of one action \(\alpha\) of \(G\) on \(N\). Then every class contains only countably many of the actions \(\gamma^S\) with \(S\in\mathcal T\). If we choose one of them in every class that occurs, we get a set as in Theorem~\ref{thm:A}.

Suppose that this is false. Then there are an uncountable set \(\mathcal T_1\subseteq\mathcal T\) and for every \(S\in\mathcal T_1\) an automorphism \(\delta_S\) of \(G\), an isomorphism \(\Phi_S\) of \(N\vnt R_S\) onto \(N\) and unitary elements \(w_g^S\in N\) with
\begin{equation}\label{e:manyactions}
\Phi_S\circ(\id\otimes\alpha_g^S)\circ\Phi_S^{-1}=\Ad w_g^S\circ\alpha_{\delta_S(g)}\qquad(g\in G).
\end{equation}
Let \(F\) and \(\eps\) be as in Proposition~\ref{p:closeactions}. There are only countably many maps of the finite set \(F\) into \(G\). So we can make \(\mathcal T_1\) smaller, but still uncountable, such that for \(g\in F\) the element \(\delta_S(g)\) is the same for all \(S\in\mathcal T_1\).

\subsection{Factors of type \texorpdfstring{\(\II_1\)}{II\_1}}

The unitary group of \(N\) is a separable metric space for the distance \(\|u-v\|_2\), and so is a finite power of it. Hence there are \(S\ne S'\) in \(\mathcal T_1\) with \(\|w_g^S-w_g^{S'}\|_2\le\frac12\eps\) for all \(g\in F\). Then the two actions \eqref{e:manyactions} for \(S\) and \(S'\) satisfy the condition of Proposition~\ref{p:closeactions} with \(M=M'=N\), and \(S\) and \(S'\) differ only by finitely many elements, in contradiction to the choice of \(\mathcal T\).

\subsection{Infinite factors}

Let \((\tilde N,\theta,\tau)\) be the core of \(N\): \(\tilde N\) is a semifinite von Neumann algebra with separable predual, \(\tau\) is a faithful normal semifinite trace, \(\theta\) is a flow on \(\tilde N\) with \(\tau\circ\theta_s=\ee^{-s}\tau\), and \(N\) is the algebra of its fixed points \cite{Tak73}, \cite[Theorem~3.5]{FT01}. These properties determine the core up to isomorphism, and every isomorphism \(\Phi\) between factors has a unique extension to an isomorphism \(\tilde\Phi\) between their cores that preserves the traces and commutes with the flows. For unitary \(w\in N\) the extension of \(\Ad w\) is \(\Ad w\). Let \(Z\) be the centre of \(\tilde N\).

The flow \(\theta\otimes\id\) on \(\tilde N\vnt R_S\) scales the trace \(\tau\otimes\tr\), where now \(\tr\) is the tracial state of \(R_S\), and \(N\vnt R_S\) is its fixed point algebra. So this is the core of \(N\vnt R_S\), and \(\Phi_S\) extends to an isomorphism \(\tilde\Phi_S\) of \(\tilde N\vnt R_S\) onto \(\tilde N\). By \eqref{e:manyactions}
\[
\tilde\Phi_S\circ(\id\otimes\alpha_g^S)\circ\tilde\Phi_S^{-1}=\Ad w_g^S\circ\tilde\alpha_{\delta_S(g)} .
\]
These automorphisms are the identity on \(Z\), because the centre of \(\tilde N\vnt R_S\) is \(Z\otimes1\). The algebra \(\tilde N\cong\tilde N\vnt R_S\) is semifinite and properly infinite, and it has no direct summand of type \(\mathrm I\). So it is of type \(\II_\infty\).

\emph{A common finite corner.} We choose a projection \(f\in\tilde N\) with \(\tau(f)=1\) and the central support \(1\). For \(S\in\mathcal T_1\) the values of the central trace on the finite projections of \(\tilde N\) show that there is a projection \(e_S\in\tilde N\) with
\[
\tau(ze_S)=(\tau\otimes\tr)\bigl((z\otimes1)\,\tilde\Phi_S^{-1}(f)\bigr)
\]
for all projections \(z\in Z\). Then \(e_S\otimes1\) and \(\tilde\Phi_S^{-1}(f)\) are equivalent finite projections in \(\tilde N\vnt R_S\), and so there is a unitary element that carries one to the other. So we can change \(\tilde\Phi_S\) by an inner automorphism and get an isomorphism \(\Psi_S\) of \(\tilde N\vnt R_S\) onto \(\tilde N\) with \(\Psi_S(e_S\otimes1)=f\) and
\[
\beta_g^S=\Psi_S\circ(\id\otimes\alpha_g^S)\circ\Psi_S^{-1}=\Ad v_g^S\circ\tilde\alpha_{\delta_S(g)}
\]
with unitary elements \(v_g^S\in\tilde N\). We fix an element \(S_0\in\mathcal T_1\) and set \(\beta=\beta^{S_0}\) and \(y_g^S=v_g^S(v_g^{S_0})^*\) for \(g\in F\). Then \(\beta_g^S=\Ad y_g^S\circ\beta_g\) for \(g\in F\), because \(\delta_S(g)=\delta_{S_0}(g)\). Both actions fix \(f\), and so \(y_g^S\) commutes with \(f\). On the finite algebra \(\tilde N_f=f\tilde Nf\) with the tracial state \(\tau\) we have therefore
\[
\beta_g^S=\Ad(y_g^Sf)\circ\beta_g\qquad(S\in\mathcal T_1,\ g\in F),
\]
and the restriction of \(\beta^S\) to \(\tilde N_f\) is conjugate to the action \(\id\otimes\alpha^S\) on \(\tilde N_{e_S}\vnt R_S\). Since the unitary group of \(\tilde N_f\) is separable, there are \(S\ne S'\) in \(\mathcal T_1\) with
\[
\sum_{g\in F}\|y_g^Sf-y_g^{S'}f\|_2^2<\tfrac14\eps^2 .
\]

\emph{Central decomposition.} Let \(\tilde N_f=\int^\oplus N_x\dd\mu(x)\) be the central decomposition, where \(\mu\) is the probability measure on \(X\) with \(L^\infty(X,\mu)=Z\) that is defined by \(\int z\dd\mu=\tau(zf)\). Then almost all \(N_x\) are factors of type \(\II_1\), and \(\tau\) is the integral of their tracial states. An isomorphism between algebras in standard form is implemented by a unitary operator, and if it is the identity on the centre, then this operator is decomposable. So the actions \(\beta^S\) and \(\beta^{S'}\) on \(\tilde N_f\) are decomposed too. If we identify the centres of \(\tilde N_{e_S}\vnt R_S\) and \(\tilde N_{e_{S'}}\vnt R_{S'}\) with \(Z\) by the isomorphisms \(\Psi_S\) and \(\Psi_{S'}\), then these isomorphisms are decomposed in the same way. For almost every \(x\) we get actions \(\beta^{S,x}\) and \(\beta^{S',x}\) of \(G\) on \(N_x\) that are conjugate to the actions \(\id\otimes\alpha^S\) on \(M_x\vnt R_S\) and \(\id\otimes\alpha^{S'}\) on \(M'_x\vnt R_{S'}\), where \(M_x\) and \(M'_x\) are finite factors that occur in the central decompositions of \(\tilde N_{e_S}\) and \(\tilde N_{e_{S'}}\). For the points \(x\) of a set of positive measure the components of \(y_g^Sf\) and \(y_g^{S'}f\) in \(N_x\) have a distance less than \(\frac12\eps\) for all \(g\in F\). So \(\beta^{S,x}\) and \(\beta^{S',x}\) satisfy the condition of Proposition~\ref{p:closeactions} for these \(x\). Again \(S\) and \(S'\) differ only by finitely many elements, and this is a contradiction. \qed

\begin{remark}\label{r:brv}
The decomposition over the centre of the core can also be combined with the lemma of Brothier and Vaes, and then no counting is needed. Let \(\Lambda_1\) and \(\Lambda_2\) be infinite countable amenable groups in which the elements with finitely many conjugates form a group without torsion. For \(i=1,2\) let \(R_i\) be the factor and \(\alpha^i\) the action of \(G\) on \(R_i\) that are defined like \(R_S\) and \(\alpha^S\), with \(\Lambda_i\) in place of \(\Lambda_S\); then \(R_i\cong R\) by \cite{Con76}. Suppose that \(\id_N\otimes\alpha^1\) and \(\id_N\otimes\alpha^2\) are outer conjugate up to an automorphism of \(G\). The isomorphism extends to an isomorphism of \(\tilde N\vnt R_1\) onto \(\tilde N\vnt R_2\) that carries \(Z\otimes1\) onto \(Z\otimes1\), and we decompose it over the centre. This gives factors \(N_1\) and \(N_2\) of type \(\II\), which occur in the central decomposition of \(\tilde N\), such that \(\id\otimes\alpha^1\) on \(N_1\vnt R_1\) and \(\id\otimes\alpha^2\) on \(N_2\vnt R_2\) are outer conjugate up to an automorphism of \(G\). Now \cite[Lemma~3.3]{BrV15} with \(D_i=N_i\vnt\bigotimes_{\Lambda_i}M_2(\CC)\) shows that \(\Lambda_1\cong\Lambda_2\). So nonisomorphic groups \(\Lambda\) of this kind, for instance nonisomorphic subgroups \(\Lambda\ne0\) of the group of the rational numbers, give actions in different classes.
\end{remark}

\end{document}